\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=25mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Exact sampling of unrooted forests},
 pdfauthor={Mack Grenfell},
 pdfsubject={Preprint. Developed and written with OpenAI Codex under Mack Grenfell's direction. No human mathematical review or peer review.},
 pdfkeywords={uniform forests, loop erasure, heaps of cycles, perfect sampling},
 linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}{-2.6ex plus -.4ex minus -.2ex}{1.1ex plus .2ex}{\large\bfseries\color{coal}}}

\makeatother
\newtheoremstyle{article}{8pt}{8pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{article}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\topic}[1]{\par\medskip\noindent{\color{coal}\bfseries #1.}\enspace}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\HH}{\mathcal H}
\newcommand{\Cov}{\operatorname{Cov}}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Exact sampling of unrooted forests\par}
\vspace{9pt}
{\color{slate}Mack Grenfell\hfill 31 December 2026\par}
\vspace{13pt}
\small\textbf{Abstract.}
A loop-erased walk with one extra choice at each vertex samples a uniform
acyclic edge set in linear expected time. The extra choice deletes the tip
of the current path. Pairing each such deletion on a nonsingleton path
with the incoming edge gives a bijection between runs and pairs consisting of a forest and
a heap of erasures. The two objects are independent. We determine the
joint law of the visit counts and the expected time spent on each path.\par
\endgroup

\section{The walk}
Let $G=(V,E)$ be a finite undirected loopless multigraph with $n$ vertices,
$m$ labelled edges and finite weights $w_e\ge0$. Discard zero-weight edges.
A forest is any acyclic edge set, with all vertices retained. Parallel pairs are cycles. Write
\[
 w(F)=\prod_{e\in F}w_e,\qquad Z=\sum_{F\ \mathrm{forest}}w(F),
 \qquad D_i=1+\sum_{e\ni i}w_e .
\]
Our target law is $\PP(F)=w(F)/Z$. Every component is unrooted. For example,
on a unit triangle the seven forests each have probability $1/7$.

Fix an order on $V$. Initially no vertices are finished. While some remain,
start a simple path at the first unfinished vertex. At its tip $i$ draw a
fresh instruction, a pop of weight one or an incident edge $e$ of weight
$w_e$, with normalizer $D_i$.
\begin{itemize}
\setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}
\item A pop deletes the tip and its incoming edge, if any. If the path
empties, finish the starting vertex and end the round without saving edges.
\item For an edge to $j$ already on the path, erase back to $j$, retaining
$j$. Otherwise append the edge and $j$. If $j$ was finished, save the
entire path, finish all its vertices and end the round.
\end{itemize}
Return the set of saved labels. Every round ends almost surely, since from
any state at most $n$ consecutive pops suffice and their probability is
uniformly bounded below on this fixed graph. There are at most $n$ rounds.

\begin{theorem}\label{thm:main}
The output has the target law. The heap of erasures defined in
Section~\ref{sec:heap} is independent of the output, as is the vector
$(N_i)_{i\in V}$ of instruction counts. Each $N_i$ is geometric on $\{1,2,\ldots\}$
with mean $D_i$. For unit weights the expected number of instructions is
$n+2m$, and the sampler uses $O(n+m)$ expected word operations and
$O(n+m)$ words of space with independent uniform random words.
\end{theorem}

\noindent If $n>0$, the first round always ends with a pop at its starting vertex.
It can be skipped by finishing that vertex at once. The count formula above
includes this round. Sections~\ref{sec:heap} and~\ref{sec:cost} prove the theorem.

\topic{The role of the pop}
Wilson's algorithm~\cite{wilson} grows a tree by chronological loop erasure.
Killing a walk by sending it to an extra root samples rooted forests
\cite{avena}. With unit killing weights, forgetting the roots multiplies
each unrooted forest weight by $\prod_{A\in\pi(F)}|A|$. Here an ordinary
pop on a longer path simply undoes its last edge. Only the singleton pop
creates a component, whose root is fixed by the order.

\newpage
\section{What the walk erases}\label{sec:heap}
An ordinary piece is a directed simple cycle of length at least two, up to
rotation, with a label on each arrow. A two-cycle may use the same edge
twice. A second kind of piece, a \emph{dimer}, is a flagged two-cycle
using one label twice. On a single edge $e$ the ordinary two-cycle has
numerator $w_e^2$ and the dimer has numerator $w_e$. In general let
$q(B)$ be the product of arrow weights for an ordinary cycle, or the single
edge weight for a dimer, divided in either case by $\prod_{i\in V(B)}D_i$.

A \emph{heap} is a finite list of pieces modulo interchanges of adjacent
vertex-disjoint pieces. Write $q(H)=\prod_{B\in H}q(B)$, counting occurrences.
Record each erased cycle in order. For a pop from a nonsingleton path,
record a dimer on the incoming edge. Retain only the resulting heap $\HH$.

\begin{proposition}\label{prop:heap}
Completed instruction histories correspond bijectively to all pairs $(F,H)$
of a forest and a heap. The same holds with one vertex $r$ initially finished
and first in the order, provided the pieces avoid $r$. Writing $U$ for the
initially unfinished vertices, in either case
\begin{equation}\label{eq:factor}
 \PP(\text{output}=F,\ \HH=H)=
 \frac{w(F)}{\prod_{i\in U}D_i}\,q(H).
\end{equation}
\end{proposition}

\begin{proof}
Each saved path adds new vertices to exactly one finished component.
A singleton pop starts a component. Finished components never merge, so
the arrows of the saved paths point towards the least vertex of each tree.
Each erasure uses one instruction per vertex it meets. A dimer uses
the incoming edge and the pop. What remains at each $i\in U$ is
one final instruction, a parent arrow or a singleton pop.

Conversely, pick a representative list of $H$. At each $i\in U$ put the
outgoing arrows of its pieces in list order, flagging both arrows of a dimer.
Append the final instruction from $F$ oriented as above, with a stop at a
root. Disjoint swaps leave these queues unchanged. Follow front arrows
from each prescribed start, initially ignoring flags. Leave path arrows in
place until their cycle is erased or the path is saved.

Number the pieces by list position and give final entries index $\infty$.
If a front arrow of index $k<\infty$ leads to $j$, the queue at $j$ still
contains the entry of piece $k$ until that piece is removed. Thus the front index at $j$ is at most $k$.
Around a cycle all indices must agree, and final arrows alone are acyclic.
Hence erasing a cycle removes one whole piece, first at all its vertices.
Deleting it leaves the queues of the remaining list. Inductively no remaining piece touches
a finished vertex. Indeed a path reaching a finished vertex or a stop uses
only final arrows, and a stop must be at the start since the root is least
in its tree and the start is least among unfinished vertices. The surviving
prefix after an erasure still consists of front arrows, since no arrow of
the prefix has its tail among the deleted piece's vertices. Replay is finite
since erasures consume pieces, rounds finish vertices and paths are simple.
Every piece is gone when the last vertex finishes.

For a flagged cycle replace its closing arrow by a pop. This has the same
effect on the path, even if the first arrow waited through other erasures.
The deletion order preserves every overlapping pair, hence gives the same
heap by moving each deleted piece past disjoint predecessors. Conversely,
an arrow waiting on a path prevents any new departure from its tail until
it is erased or saved. Thus recording a run recovers the queues in departure
order, with precisely the flagged reversals just described. This proves
inversion. Multiplying instruction probabilities gives~\eqref{eq:factor}.
\end{proof}

\newpage
\section{Independence and cost}\label{sec:cost}
Summing~\eqref{eq:factor} shows that the heap sum is $\prod_{i\in U}D_i/Z$,
that the output has law $w(F)/Z$, and that it is independent of $\HH$.
For $i\in U$, $N_i$ is one plus the number of pieces meeting $i$.
This proves independence of the count vector also when $r$ starts finished,
taking $N_r=0$.

The chronological list can carry more information. Order the vertices
$0,\ldots,5$ naturally and take unit edges $14,40,23,45$. Condition on the
heap of two dimers on $23$ and $45$. With empty output, $23$ is erased
first. With output $\{14,40\}$, the path from $1$ encounters $4$ before the
round from $2$, so $45$ is erased first. Both pairs have positive probability.

\topic{A generating function}
Use the full run. For $p_i\ge0$ adjoin a new, initially finished vertex
$\partial$ with edges $i\partial$ of weights $p_i$. Its forest sum is
\[
 Z(p)=\sum_F w(F)\prod_{A\in\pi(F)}\left(1+\sum_{i\in A}p_i\right),
\]
where $\pi(F)$ is the component partition. Each tree can use at most one
new edge. The probability of using none is $Z/Z(p)$. Every such history
is an original history with a changed denominator at every departure.
Consequently
\begin{equation}\label{eq:transform}
 \E\prod_i\left(\frac{D_i}{D_i+p_i}\right)^{N_i}
 =\frac{Z}{Z(p)}=\E\exp\left(-\sum_i p_i L_i\right),
\end{equation}
where $L_i$ sums fresh independent exponential holding times of rate $D_i$
over the $N_i$ visits. Thus $(L_i)$ too is independent of the output.

Varying only $p_i$ gives $Z(p)/Z=1+p_i$, so $L_i$ is unit exponential.
Substituting \mbox{$z=D_i/(D_i+p_i)$} in the same identity yields $\E z^{N_i}=z/(D_i-(D_i-1)z)$, the
asserted geometric law.
For $i\ne j$ the coefficient of $p_i p_j$ in $Z(p)/Z$ is $1-C_{ij}$, where
$C_{ij}=\PP_F(i\leftrightarrow j)$. Taking the mixed derivative of the log
of~\eqref{eq:transform} at zero and conditioning on the counts gives
\[
 \Cov(L_i,L_j)=C_{ij},\qquad \Cov(N_i,N_j)=D_iD_j C_{ij}.
\]
Thus counts at different vertices can be dependent. Skipping the first
round at $v$ saves $D_i C_{iv}$ instructions in expectation at $i$, as
shown in Section~\ref{sec:paths}.

\topic{Work}
Put $T=\sum_i N_i$ and $D=\sum_i D_i=n+2\sum_e w_e$. Then $\E T=D$.
For $D>0$ and $0<\theta<1$, convexity, the geometric law and $e^{-x}\ge 1-x$ give
\[
 \E e^{\theta T/D}\le\sum_i\frac{D_i}{D}
 \frac{1}{1+D_i(e^{-\theta/D_i}-1)}\le\frac{1}{1-\theta}.
\]
Hence $\PP(T\ge tD)\le t e^{1-t}$ for $t\ge1$ by taking $\theta=1-1/t$
for $t>1$. Omitting the first round can only reduce $T$ when coupled by identical later rounds.

Store adjacency arrays, a stack with inverse positions, finished flags and
a forward start scan. Charge each deletion to a push and every saved
path to newly finished vertices. For unit weights use $\lceil\log_2 D_i\rceil$
fresh bits per trial, rejecting values at least $D_i$. The bit lengths can
be tabulated in linear time. With words of $\Theta(\log(2+n+m))$ bits large
enough for indices, each trial costs constant time and each choice needs fewer
than two trials on average. The expected bit demand is $O((n+m)\log(2+m))$
when bits are taken as needed. Neither the heap nor the counts need be
stored. This proves Theorem~\ref{thm:main}.

\newpage
\section{The law of a single round}\label{sec:paths}
Start at $u$ with no finished vertices in $V$. In addition to the usual
instructions allow a jump to $\partial$ of weight $p_i$ at $i$, terminating
the round. Use exponential holding times of rate $D_i+p_i$. For a simple
labelled path $s$ from $u$, including the singleton, let $M(s)$ be the time
spent with exactly that stack. Write $S=V(s)$ and $w(s)$ for its edge product.
Define $Z^S(p)$ on $V\setminus S$ by deleting $S$ and adding to each
remaining $p_j$ the total weight of edges from $j$ into $S$.

\begin{proposition}\label{prop:path}
For every such path,
\[
 \E M(s)=\frac{w(s) Z^S(p)}{Z(p)}
 =\PP\bigl(s\subseteq F,\ u\not\leftrightarrow\partial\bigr)
\]
in the enlarged forest model. With $p=0$, the probability that the walk
first visits $v\ne u$ with stack $s$ ending at $v$ equals $\PP_F(s\subseteq F)$.
\end{proposition}

\begin{proof}
For a path ending at $i$ with $p_i>0$, the probability of leaving $s$ via
$i\partial$ equals $p_i\E M(s)$, since each visit contributes $1/(D_i+p_i)$ in mean time and
$p_i/(D_i+p_i)$ in exit probability.
Run the sampler with $\partial$ initially finished and $u$ first among the
others. This exit occurs exactly when the output contains $s$ followed by
$i\partial$, since a failed first round leaves $u$ permanently separated
from $\partial$ and a successful one fixes their unique path.
Contracting that route gives total weight $p_i w(s)Z^S(p)$. Cancel $p_i$.
The formula extends to $p_i=0$ by continuity. On bounded sets of rates
the consecutive-pop bound gives a uniform geometric tail in blocks of $n$
steps, and holding time means are at most one.

For the event on the right, each tree outside $S$ may attach once to $s$,
attach once to $\partial$, or do neither. A second attachment would make
a cycle or connect $u$ to $\partial$. These choices give precisely $Z^S(p)$.
For first visits order $v$ first and $u$ second, with $v$ initially finished and no extra pins. Up to the hit or extinction this is the original walk. The first
round saves exactly the forest path to $v$ if it exists.
\end{proof}

\noindent Summing over paths ending at $i$ gives mean time at $i$ equal to
$\PP(u\leftrightarrow i,\ u\not\leftrightarrow\partial)$, by uniqueness of
paths. At $p=0$ the first round therefore uses $D_i C_{ui}$ instructions
at $i$ in expectation, with $C_{uu}=1$. This proves the saving stated above.

\topic{Large weights}
A single edge of weight $2^b$ already costs $2+2^{b+1}$ expected
instructions in the full run. Instead choose a heaviest current edge $uv$ of weight $W>0$
and run one round from $u$ to the sole finished vertex $v$. Save and contract
the path on success. On failure identify $u,v$. Discard loops, retain parallel
labels and repeat with fresh randomness until no edges remain.

By Proposition~\ref{prop:path} these outcomes expose the path, or separation,
in a target forest. Contracting the path gives a bijection to quotient forests
with a fixed weight multiplier. On failure identification gives a weight-preserving
bijection. It joins two trees at a vertex, and splitting that vertex in a
quotient forest cannot create a cycle or a path between the split vertices. Thus recursive
sampling is exact. Treat $v$ as $\partial$, summing parallel pin weights. The mean time at each
other vertex is at most $\PP_F(u\not\leftrightarrow v)\le 1/(1+W)$, since
adding $uv$ to any separated forest multiplies its weight by $W$.
Multiplying each mean time by the corresponding current rate $D_i$ and
summing bounds the conditional expected count by $(n+2mW)/(1+W)\le n+2m$
per round. Each round reduces the vertex count.

Rebuilding the graph and cumulative weights costs
$O(n+m)$ additions and comparisons per round. With binary search this
gives $O(n(n+m)\log(2+m))$ expected arithmetic and comparison operations,
plus the cost of exact draws from local totals. For integer weights of at
most $b$ bits these totals use $O(b+\log(2+m))$ bits.

\newpage
\topic{Changing targets can destroy independence}
Take unit edges $01,02,21,23$, choosing the first surviving label in this
list and starting at its first endpoint, carried along under identification.
Write $T'$ for the total instruction count. The event $T'=3$ requires
no erasures, since each unerased instruction accounts for one vertex
reduction. For empty output this forces three singleton pops with respective
denominators $3,3,2$. For output $\{02,21\}$ it forces $0\to2\to1$ and
then a singleton pop, with denominators $3,4,2$. The joint probabilities
with $T'=3$ are $1/18$ and $1/24$, although the outputs are equiprobable.

\section{Relation to earlier work}
Wilson \cite[\S3]{wilson} proved independence of the tree and the popped cycles. The dimer construction extends this independence to unrooted forests. Viennot's path--heap bijection for individual walks is proved by
Helmuth~\cite[Theorem~A.5]{helmuth}. The use of heaps to study Wilson's algorithm and occupation counts goes
back at least to Marchal~\cite{marchal}. Fanuel and Bardenet
\cite[\S5.7]{fanuel} treat heaps and running times for cycle-rooted
forests. The correction from vertex to edge markings in unrooted forest
enumeration is also classical \cite{liu,fermion}. In particular,
\cite[Eq.~(13)]{fermion} uses $|V(A)|-|E(A)|=1$ on each tree. In the
present bijection a dimer records the single edge instruction paired with
a pop. This distinguishes it from an ordinary two-cycle on that edge.

Anari et al.~\cite[Theorem~2]{anari} give a nearly linear approximate
sampler for the forest law. Perfect sampling in expected polynomial time
for uniform forests also follows by applying the conversion of
G\"obel et al.~\cite[Theorem~1]{gobel} to the rapidly mixing down-up
walk of Anari et al. Indeed in the lift used in the proof of \cite[Theorem~2]{anari},
a forest of size $k$ has $\binom{r}{k}$ equally weighted lifts for graphic
rank $r$. The state count is at most $2^{m+r}$
and the minimum stationary mass is at least $2^{-m-r}$. Transitions can be computed by enumerating the
one-element exchanges. The results here concern the local pop rule,
its linear expected word bound for unit weights and the joint erasure law.
We make no claim of historical priority.

\noindent{\footnotesize Developed and written with OpenAI Codex under Mack
Grenfell's direction. Finite checks use exact arithmetic. There has been
no human mathematical review or peer review.\par}
\end{document}